\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,left=1.04in,right=1.04in,top=0.91in,bottom=0.91in,headheight=14pt,headsep=12pt,footskip=28pt]{geometry}
\usepackage{graphicx,xcolor,caption,fancyhdr,titlesec,needspace}
\definecolor{pine}{HTML}{1B524D}
\definecolor{slate}{HTML}{43545A}
\titleformat{\section}{\Large\bfseries\color{pine}}{\thesection}{.58em}{}
\titleformat{\subsection}{\large\bfseries\color{slate}}{\thesubsection}{.58em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .7ex minus .2ex}{1ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .2ex}{.7ex}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Conditional information across locally processed buffers in commuting Gibbs chains},pdfauthor={Mark Gladden - Astra models}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\cN}{\mathcal N}
\newcommand{\cG}{\mathcal G}
\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\cp}{\succeq_{\mathrm{CP}}}
\newcommand{\bits}{\log_2}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:#1}}}
\title{Conditional information across locally processed buffers in commuting Gibbs chains}
\author{Mark Gladden - Astra models\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\thispagestyle{plain}
\noindent{\color{pine}\rule{\textwidth}{1.3pt}}\par\vspace{8pt}
{\raggedright\fontsize{19.5}{23}\selectfont\bfseries
 Conditional information across locally\\processed buffers in commuting Gibbs chains\par}
\vspace{10pt}
\noindent Mark Gladden - Astra models\qquad{\small\color{slate}EQP.ai research laboratory}\par
\vspace{7pt}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{0pt}\setlength{\rightmargin}{0pt}}\item\small\noindent\textbf{\color{pine}Abstract.}\ }{\end{list}}
\begin{abstract}
We prove exponential decay of the conditional mutual information between the ends of an open, finite-range commuting Gibbs chain after independent quantum channels act throughout the intervening buffer. At fixed local dimension, interaction range and strength, the estimate holds for every fixed inverse temperature \(0\le\beta<\infty\), for arbitrary end-region lengths and finite-dimensional outputs. The channels need not be unital or invertible. In a nearest-neighbor chain of local dimension at most \(D\) and bond norm at most \(\kappa\), a buffer of \(m\) sites gives an upper bound of \(2\log_2 D\,(1-e^{-2\beta\kappa})^m\) bits. The proof constructs a sequential Gibbs generator whose continuing memory can be reset with positive weight while leaving the emitted marginal unchanged. We give a semidefinite certificate for this condition and an error bound for approximate generators. On commuting strips it gives a necessary logarithmic width for sustained endpoint information. Thermal Bell bonds distinguish conditional information from entanglement and exhibit a depth-three inter-site buffer circuit for which the information does not decay.
\end{abstract}

\section{What a processed buffer can reveal}

Consider a chain whose thermal state is a product of two-qubit states on adjoining sites' bond halves. Before processing, the two ends can be independent even conditional on all the intervening sites. Now measure the two halves \emph{within} each intervening site in a Bell basis and retain the outcomes. Conditional on the record, the distant ends can be correlated. This is entanglement swapping with imperfect links. Replacing a buffer by a measurement record changes what is being conditioned on. The data-processing inequality does not say that conditional mutual information decreases under this replacement.

The question is whether one can bound the information that \emph{any} such product operation reveals at long distances, even when its outputs remain quantum and the end regions grow. We answer it for commuting interactions on a finite open chain. Write \(A,B,C\) for consecutive, nonempty intervals that partition the chain, in spatial order. The state after buffer processing is
\begin{equation}\label{eq:state}
 \rho'=\left(\id_A\otimes\bigotimes_{i\in B}\cE_i\otimes\id_C\right)
 \left(e^{-\beta H}/\Tr e^{-\beta H}\right).
\end{equation}
Each \(\cE_i\) is a completely positive trace-preserving (CPTP) map, chosen independently in the sense that their \emph{joint operation is their tensor product}. They need not be identical. There is no shared random choice of a product, shared ancilla, or adaptation to earlier outputs. Let \(B'\) denote all the retained outputs. In bits,
\[
 I(A:C\mid B')=S(AB')+S(B'C)-S(B')-S(AB'C),
 \qquad S(X)=-\Tr\rho_X\bits\rho_X.
\]
For a classical \(B'\) this is an outcome-probability-weighted mutual information. The bound below is not uniform in normalized postselected branches. For a quantum \(B'\) there need not be any classical record at all.

\Needspace{11\baselineskip}
\begin{theorem}[Processed nearest-neighbor chain]\label{th:nn}
Let \(H=\sum_{i=1}^n k_i+\sum_{i=1}^{n-1}h_i\) on an open chain, with \(k_i\) onsite, \(h_i\) supported on \(\{i,i+1\}\), and all these Hermitian terms pairwise commuting. Suppose \(\dim\cH_i\le D\) and \(\|h_i\|\le\kappa_i\). For \(0\le\beta<\infty\), arbitrary finite-dimensional product buffer channels in \eqref{eq:state} satisfy
\begin{equation}\label{eq:main}
 I(A:C\mid B')_{\rho'}\le 2\bits D\prod_{i\in B}(1-e^{-2\beta\kappa_i}).
\end{equation}
In particular, a common bound \(\kappa\) gives \(2\bits D\,(1-e^{-2\beta\kappa})^{|B|}\). The estimate does not depend on the sizes of \(A,C\), the output dimensions, or the onsite field strengths.
\end{theorem}

The cut for factor \(i\) is immediately to the right of site \(i\). Even one vanishing crossing norm kills the product. The constants are sufficient, not optimal. Section~\ref{sec:finite} derives a finite-range version under a bound on the sum of local interaction norms. No conclusion is claimed for noncommuting interactions.

\paragraph{Relation to earlier results.}
Bravyi and Vyalyi supply the interaction-algebra structure of commuting bonds \cite{bv}; exact quantum Markov states and networks admit related decompositions \cite{hjpw,bp}. These are statements before buffer processing. The all-temperature Gibbs bound of Nishikawa and Kuwahara also conditions on the original buffer \cite{nk}. A channel on that buffer does not inherit the bound by data processing.

Zhang and Gopalakrishnan treat \emph{processed} Gibbs states at high temperature on more general geometries; their quantum estimate assumes unital, commutation-preserving noise \cite{zg}. Their weak-decoherence result for classical and commuting-Pauli Hamiltonians instead restricts the noise strength \cite{zgweak}. Here there is no small-noise assumption, but the interactions commute and the geometry is one-dimensional. The bounded-block mixture for one-dimensional thermal states in \cite{pc} constrains localizable entanglement, not all conditional correlations. In Section~\ref{sec:bell} the conditional end states can be separable while the CMI is positive.

Chen, Kato and Brand\~ao prove a one-step contraction of the same form for a sequential channel with a branch that forgets its input on \emph{both} outputs \cite[Prop.~III.2]{ckb}. Our channel can transmit its input perfectly into the emitted site. We instead reset the continuing memory while preserving the emission. Section~\ref{sec:certificate} compares this with full-output Doeblin and contraction coefficients \cite{doeblin,cond}. We do not claim the structural decomposition, minorization strategy or Bell mechanism as new.

\paragraph{Proof strategy.}
Generate the thermal chain from left to right. After some of the buffer has been processed, write \(P\) for all of its outputs and \(M\) for the memory from which the rest will be produced. A bound on \(I(A:M\mid P)\) is useful only if it survives the addition of the \emph{next output} to the conditioning system. We show that the same emission can arise either with an independent next memory or with a residual channel. This equality of emissions prevents a hidden choice of branch from creating extra conditional correlations. Positivity of the actual Gibbs bonds gives a uniform weight for the independent branch (Figure~\ref{fig:reset}).

\section{A reset that leaves the emission unchanged}\label{sec:reset}

Write \(\cN:M\to EM'\) for a CPTP map and \(\cG=\Tr_{M'}\circ\cN\) for its emission. If \(\nu\) is a state on \(M'\), let \((\cG\otimes\nu)(X)=\cG(X)\otimes\nu\). The order \(\cN\cp\mathcal F\) means that the difference of the maps is completely positive. This matters when \(M\) is entangled with the end region or previous emissions.

\begin{lemma}[Emission-preserving minorization]\label{lem:reset}
Suppose \(0<p\le 1\) and \(\cN\cp p(\cG\otimes\nu)\). This comparison survives every CPTP postprocessing of \(E\). For arbitrary finite-dimensional quantum systems \(A,P\) and any \(\omega_{APM}\),
\begin{equation}\label{eq:step}
 I(A:M'\mid PE)_{(\id_{AP}\otimes\cN)(\omega)}
 \le (1-p)I(A:M\mid P)_\omega .
\end{equation}
\end{lemma}
\begin{proof}
For \(p<1\) put \(\cR=(\cN-p(\cG\otimes\nu))/(1-p)\). This is CPTP and \(\Tr_{M'}\circ\cR=\cG\). Denote the residual output state by \(\omega_R\), and put \(Q=PE\). The two branches have the same \(AQ\) marginal.

For the proof only, attach a classical flag \(F\) recording the branch. The common marginal gives \(\omega_{AQF}=\omega_{AQ}\otimes\omega_F\), hence \(I(A:F\mid Q)=0\). Data processing (discard \(F\) on the memory side) and the chain rule yield
\[
 I(A:M'\mid Q)\le I(A:FM'\mid Q)
 =I(A:F\mid Q)+I(A:M'\mid QF).
\]
The last term is the weighted mean of the two branch CMIs. In the reset branch \(M'\) is independent even of \(AQ\); in the residual branch the chain rule and data processing give
\[
 I(A:M'\mid PE)_{\omega_R}
 \le I(A:EM'\mid P)_{\omega_R}\le I(A:M\mid P)_\omega .
\]
The flag is not among the observer's outputs. This proves \eqref{eq:step}. At \(p=1\) the CP difference has zero trace on each state and vanishes. Finally, composing the CP difference with \(\Lambda_E\otimes\id_{M'}\) yields the same comparison with emission \(\Lambda_E\circ\cG\).
\end{proof}

\begin{figure}[htbp]
\centering\includegraphics[width=.965\linewidth]{figures/matched-reset.pdf}
\caption{\textbf{One step of the matched reset.} Both branches have the same joint marginal on \(APE\), even with arbitrary quantum side information. The continuing memory is independent in the reset branch. On this fixed-marginal slice the CMI of the mixture is at most the weighted mean, giving the factor \(1-p\). The diagram shows the decomposition for \(0<p<1\); no branch label is supplied to the observer.}\label{fig:reset}
\end{figure}

A reset component alone does not guarantee the contraction factor in the lemma, even for classical bits. Let \(A=M\) be a fair bit. With probability \(1/2\), emit \(E=M\) and set \(M'=0\). Otherwise set \(E=0\) and \(M'=M\). Given \(E=0\), which occurs with probability \(3/4\), \(A=M'\) has probability \(1/3\) of being one. Given \(E=1\) both are deterministic. Thus \(I(A:M'\mid E)=\frac34h_2(1/3)\simeq 0.68872\) bits, exceeding \(\frac12 I(A:M)=0.5\) bits. Here \(h_2\) is binary entropy. The first branch really does reset the memory, but its emission can reveal which branch occurred.

\section{The sequential Gibbs generator}\label{sec:generator}

\subsection{Sector factors and the law of a finite open chain}
Apply the finite-dimensional commuting interaction-algebra decomposition \cite[Lemmas 7--8]{bv} at each site. The algebra generated by local coefficients of the left bond commutes with the one generated by coefficients of the right bond: expanding the adjacent-bond commutator in independent matrix bases on the two exterior sites gives precisely the commutators of their coefficients. The onsite term commutes with both. Decomposing into the joint types of these two commuting finite-dimensional algebras yields
\begin{equation}\label{eq:split}
 \cH_i=\bigoplus_s L_i^s\otimes U_i^s\otimes R_i^s.
\end{equation}
Here \(s\) indexes inequivalent pairs of irreducible left and right representations of the two algebras. All copies of the same pair are grouped in its multiplicity space \(U_i^s\). On such a block the joint algebra acts as the full matrix algebra on \(L_i^s\otimes R_i^s\) and as the identity on \(U_i^s\). Its commutant therefore acts only on \(U_i^s\); it cannot mix inequivalent pairs. This also applies to commuting Hermitian terms, not just to projectors. As a result, onsite \(k_i^s\) acts on \(U_i^s\) and \(h_i^{s,t}\) acts on \(R_i^s\otimes L_{i+1}^t\) at fixed sectors \(s,t\). Compression gives \(\|h_i^{s,t}\|\le\kappa_i\). Sector-dependent scalars cause no difficulty. The local identification in \eqref{eq:split} is a change of coordinates, not an additional gate imposed on the physical channels.

Figure~\ref{fig:sector} shows the factors on either side of a cut.
\begin{figure}[htbp]
\centering\includegraphics[width=.94\linewidth]{figures/sector-bond.pdf}
\caption{\textbf{Two sites at fixed sector labels.} The central bond occupies \(R_i^s\) and \(L_{i+1}^t\); dashed lines indicate the neighboring bonds. The onsite terms act on the separate \(U\) factors. At fixed labels the solid bracket marks the only thermal factor crossing the cut, not an extra gate. The finite-chain sector probabilities must still be included.}\label{fig:sector}
\end{figure}

At fixed \(\boldsymbol s=(s_1,\ldots,s_n)\), the thermal state factors over the onsite multiplicities, the disjoint bond factors, and the free end factors \(L_1^{s_1}, R_n^{s_n}\). Define
\[
 z_{0,i}(s)=\Tr e^{-\beta k_i^s},\qquad z_i(s,t)=\Tr e^{-\beta h_i^{s,t}} .
\]
Thus the probability of \(\boldsymbol s\) is proportional to
\[
 \dim L_1^{s_1}\,\dim R_n^{s_n}
 \prod_{i=1}^{n} z_{0,i}(s_i) \prod_{i=1}^{n-1} z_i(s_i,s_{i+1}).
\]
It is important to keep the suffix weights of this actual finite chain: transition probabilities obtained just by normalizing \(z_i(s,t)\) need not give its state. Set
\begin{align}
 b_n(s)&=\dim R_n^s, &
 f_i(t)&=z_{0,i+1}(t)b_{i+1}(t), &
 b_i(s)&=\sum_t z_i(s,t) f_i(t)\quad(i<n).
 \label{eq:messages}
\end{align}
All are strictly positive. The recurrence sums the weights of all sites strictly to the right conditional on the current sector. The initial law is proportional to \(\dim L_1^s\, z_{0,1}(s)b_1(s)\) and the transition from \(s\) to \(t\) has probability \(z_i(s,t)f_i(t)/b_i(s)\).

\subsection{A memory no larger than one physical site}
The input memory at site \(i\) is \(M_i=\bigoplus_s L_i^s\), so \(\dim M_i\le \dim\cH_i\). Denote its sector projections by \(\Pi_s\). Conditional on \(s\) we require both the emitted right half \(R_i^s\) and the next memory \(M_{i+1}\). Define a state on their tensor product by
\begin{equation}\label{eq:sigma}
 W_i^s=\bigoplus_t f_i(t)e^{-\beta h_i^{s,t}},\qquad
 \sigma_i^s=W_i^s/b_i(s),\qquad a_i^s=\Tr_{M_{i+1}}\sigma_i^s.
\end{equation}
The block trace gives exactly the transition law above. Prepare the onsite state \(\tau_{0,i}^s=e^{-\beta k_i^s}/z_{0,i}(s)\). In the natural output order the generator acts by
\begin{equation}\label{eq:gen}
 \cN_i(X)=\bigoplus_s (\Pi_s X\Pi_s)\otimes\tau_{0,i}^s\otimes\sigma_i^s.
\end{equation}
Here the outer direct sum labels the \emph{emitted} site and the inner direct sum in \(W_i^s\) labels the next memory. In \eqref{eq:gen}, \(\Pi_s X\Pi_s\) is restricted to \(L_i^s\); other tensor factors are then appended in the displayed sector. This is a CPTP map, since it pinches the sector register, preserves each incoming left factor and appends normalized states. In particular, coherences of the incoming factor with previously emitted sites are preserved within the sector.

Initialize \(M_1\) using the initial law above and the normalized identity on \(L_1^s\). At site \(n\), terminate by appending \(\tau_{0,n}^s\) and the normalized identity on \(R_n^s\). To verify generation, expand these operations in the sector basis. The probabilities of a path multiply to the finite Gibbs law by cancellation of successive \(b_i\)'s. On that path the prepared bond on \(R_i^{s_i} L_{i+1}^{s_{i+1}}\) is \(e^{-\beta h_i^{s_i,s_{i+1}}}/z_i(s_i,s_{i+1})\); its left half at site \(i+1\) is carried through by the next identity map. These independent preparations give exactly the conditional thermal operator on each path. This proves equality to the Gibbs state before any buffer processing.

\subsection{A common reset despite nonuniform sector probabilities}
The same candidate next-memory state works for every incoming sector. Set
\[
 V_i=\bigoplus_t f_i(t)\one_{L_{i+1}^t},\qquad \nu_i=V_i/\Tr V_i .
\]
Spectral calculus on each bond, using the same scalars \(f_i(t)\) on both sides, gives
\begin{equation}\label{eq:sandwich}
 e^{-\beta\kappa_i}\one_{R_i^s}\otimes V_i
 \preceq W_i^s\preceq
 e^{\beta\kappa_i}\one_{R_i^s}\otimes V_i .
\end{equation}
Taking the partial trace of the upper bound in \eqref{eq:sandwich} shows that
\(a_i^s\preceq e^{\beta\kappa_i}(\Tr V_i)\one_{R_i^s}/b_i(s)\).
Using the lower bound for the full bond then gives
\begin{equation}\label{eq:matched}
 \sigma_i^s\succeq e^{-2\beta\kappa_i}\, a_i^s\otimes\nu_i.
\end{equation}
The scalar messages may be extremely uneven, but neither their minimum nor the probability of an observation appears in the coefficient. Replacing \(\sigma_i^s\) in \eqref{eq:gen} by \(a_i^s\otimes\nu_i\) keeps the site's marginal exactly unchanged. The difference after scaling by \(e^{-2\beta\kappa_i}\) is CP: each compressed input is tensored with a positive preparation difference from \eqref{eq:matched}. This proves \(\cN_i\cp e^{-2\beta\kappa_i}(\cG_i\otimes\nu_i)\) with \(\cG_i=\Tr_{M_{i+1}}\circ\cN_i\). Full rank of the Gibbs state on its own would give no such conclusion about a channel's Choi operator.

\begin{proof}[Proof of Theorem~\ref{th:nn}]
Generate \(A\) first, writing \(M\) for the memory about to enter \(B\). Its correlation with the entire left end satisfies \(I(A:M)\le 2 S(M)\le 2\bits D\), by the Araki--Lieb inequality. At each buffered site compose the emission with its prescribed onsite channel. By Lemma~\ref{lem:reset} the matched reset survives this operation and bounds the conditional information of the next memory given all processed emissions so far. Iteration multiplies the factors in \eqref{eq:main}. After the last buffered site, generation of the whole right region is a CPTP map on the remaining memory alone. Data processing on that memory gives the asserted bound for \(C\).
\end{proof}
\section{Finite interaction range and strip width}\label{sec:finite}

\begin{cor}[Uniform finite-range bound]\label{cor:range}
Let \(H=\sum_X h_X\) be pairwise commuting on a chain of sites of dimension at most \(d\). Take integer \(r\ge1\), \(\operatorname{diam}(X)=\max X-\min X\le r\), and \(\sup_j\sum_{X\ni j}\|h_X\|\le J\). If \(\ell=|B|\ge r\), then
\[
 I(A:C\mid B')\le4r\bits d\,(1-e^{-2\beta rJ})^{\lfloor\ell/r\rfloor}.
\]
For \(\beta J>0\) let \(q=1-e^{-2\beta rJ}\). At every buffer length the bound \(K e^{-\ell/\xi}\) holds with
\[
 \xi=-r/\ln q,\qquad K=\max\{4r\bits d,\;2\beta rJ/\ln 2\}/q .
\]
At \(\beta=0\), or if all inter-site terms vanish, the CMI is zero.
\end{cor}
\begin{proof}
For \(\ell\ge r\), split \(B\) into \(\lfloor\ell/r\rfloor\) consecutive blocks of size \(r\), adding its remaining sites to the last block. Split \(A\) from its right edge and \(C\) from its left edge into size-\(r\) blocks, with any short blocks at the outer ends of the full chain (an end region shorter than \(r\) is a single end block). Every non-end block has size at least \(r\), so a term meeting three blocks would have diameter at least \(r+1\). Each block has at most \(2r\) sites. Sum the terms within each block and those crossing each block boundary separately. The resulting terms still commute. At any cut, each crossing term meets one of the last \(r\) sites on the left. Summing the sitewise norm bounds over those sites, with overcounting allowed, gives \(\sum_{X\ {\rm crossing}}\|h_X\|\le rJ\). Apply Theorem~\ref{th:nn} with \(D=d^{2r}\), noting that the physical buffer channel factors across blocks.

For \(\ell<r\), let \(\rho\) be the original Gibbs state, \(H_\times\) the sum of terms crossing \(A|BC\), and \(\pi=\rho_A\otimes\rho_{BC}\). With entropy in bits, the Gibbs variational inequality gives
\[
 (\ln 2) I(A:BC)_\rho
 \le \beta\Tr\big[H(\pi-\rho)\big]
 =\beta\Tr\big[H_\times(\pi-\rho)\big]\le 2\beta rJ .
\]
The equality uses the identical marginals of \(\pi\) and \(\rho\) on each side. By the chain rule and data processing \(I(A:C\mid B')\le I(A:B'C)\le I(A:BC)\). Finally \(q^{\lfloor\ell/r\rfloor}\le q^{\ell/r-1}\) and \(q^{\ell/r-1}\ge1\) for \(\ell<r\); these inequalities give the stated constants. The degenerate cases are product states across sites before processing.
\end{proof}

\begin{cor}[A necessary width for commuting strips]\label{cor:strip}
Let each column have at most \(w\) spins of dimension at most \(d\). The commuting terms act within or between adjacent columns. At each interface \(j\), the sum \(H_{j,j+1}\) of all crossing terms satisfies \(\|H_{j,j+1}\|\le gw\). For a tensor product of arbitrary CPTP maps on the \(L\) buffer columns,
\begin{equation}\label{eq:width}
 I(A:C\mid B')\le 2w\bits d\,(1-e^{-2\beta gw})^L
 \le 2w\bits d\,\exp(-L e^{-2\beta gw}).
\end{equation}
At fixed \(\beta,g>0\) and \(d\), any growing family with \(I(A:C\mid B')\ge i_0>0\) must have \(\liminf_{L\to\infty}w/\ln L\ge(2\beta g)^{-1}\).
\end{cor}
\begin{proof}
Use \(D=d^w\) and \(1-x\le e^{-x}\) in Theorem~\ref{th:nn}. A fixed \(i_0\) requires \(L e^{-2\beta gw}\le\ln(2w\bits d/i_0)\). Along a subsequence with \(2\beta gw\le(1-\varepsilon)\ln L\), the left side is at least \(L^\varepsilon\), while the right side is at most \(O(\ln\ln L)\). This contradiction for every \(\varepsilon>0\) proves necessity. No construction attaining this width follows.
\end{proof}

\section{Testing the reset condition}\label{sec:certificate}

Given any sequential channel, let \(J_{\cN}\) be its Choi operator formed with the unnormalized maximally entangled input vector in a fixed basis, in factor order (input reference, emission, next memory). Consider
\begin{equation}\label{eq:sdp}
 a_{\rm em}(\cN)=\max_{T\succeq 0}
 \{\Tr T: J_{\cN}\succeq J_{\cG}\otimes T\}.
\end{equation}
The feasible set is closed, contains \(T=0\), and is bounded: taking traces gives \(\Tr T\le1\) since each channel Choi operator has trace \(\dim M\). Thus the maximum is attained. A nonzero feasible \(T\) supplies precisely the reset in Lemma~\ref{lem:reset} with \(p=\Tr T,\ \nu=T/p\), by the Choi criterion for complete positivity. Conversely every such reset gives a feasible \(T\). This equivalence is with the stated \emph{certificate}, not with the property of losing conditional information in general.

For comparison, a full-output replacer would require all inputs to share a positive component on the entire output. Take \(\cN(X)=X_L\otimes\sigma_{RM'}\), where the emission is \(LR\), \(L\) is a copy of the input with dimension at least two, and \(\sigma\) is faithful. Orthogonal pure inputs on \(L\) give disjoint output supports, so no nonzero full-output replacer is dominated by \(\cN\). But \(\sigma\succeq p\,\sigma_R\otimes\nu\) for some \(p>0\), for example by taking \(\nu=\one/\dim M'\) and using the positive least eigenvalue of \(\sigma\). This gives \(a_{\rm em}>0\). Eve\-ry bit of input information may survive in the total output while none needs to survive indefinitely in the continuing memory conditional on the emissions. Definitions for contraction or replacement on the full output \cite{doeblin,cond} serve different ends.

\subsection{What an approximate certificate yields}
If the actual \(i\)-th channel \(\cN_i\) is within diamond norm \(2\delta_i\) of a reference on the same spaces with reset weight \(p_i\), let \(D_i=\dim M_{i+1}\) and \(0\le\delta_i\le1\). Define
\[
 f_D(\delta)=4\delta\bits D+
 2(1+\delta)h_2\bigl(\delta/(1+\delta)\bigr).
\]
For \(u_i=I(A:M_{i+1}\mid P_i)\) in the actual process, \(P_i=P_{i-1}E_i\), one has
\begin{equation}\label{eq:approx}
 u_m\le u_0\prod_{i=1}^m(1-p_i)+
 \sum_{j=1}^m f_{D_j}(\delta_j)\prod_{i=j+1}^{m}(1-p_i).
\end{equation}
Indeed, apply the actual and reference maps to the \emph{same actual} input including \(AP_{i-1}\). The outputs have half trace distance at most \(\delta_i\). Write their CMI as \(S(M_{i+1}\mid P_i)-S(M_{i+1}\mid AP_i)\), and use the conditional entropy continuity bound \cite[Lemma 2]{winter} once on each term. The difference is at most \(f_{D_i}(\delta_i)\). Lemma~\ref{lem:reset} applied to that input gives \(u_i\le(1-p_i)u_{i-1}+f_{D_i}(\delta_i)\), implying \eqref{eq:approx} by iteration. No dimension of a past output occurs. At fixed \(p,\delta,D\) this only bounds \(u_m\) by \((1-p)^m u_0+f_D(\delta)/p\). A small fixed error therefore does not prove decay to zero. In particular it does not extend Theorem~\ref{th:nn} to noncommuting Gibbs states.

\subsection{Why the choice of memory matters}
Exact recovery on a given state is not sufficient. For a faithful two-qubit state \(\sigma\), the Petz extension of tracing out \(M'\) is
\[
 \mathcal P(X)=\sigma^{1/2}
 \bigl(\sigma_E^{-1/2}X\sigma_E^{-1/2}\otimes\one_{M'}\bigr)\sigma^{1/2}.
\]
Although \(\mathcal P(\sigma_E)=\sigma\), its two Kraus operators \(K_j=\sigma^{1/2}(\sigma_E^{-1/2}\otimes\ket j)\), \(j=0,1\), are linearly independent by invertibility of the outer factors. Hence \(J_{\mathcal P}\) has rank two.

For \(\sigma\propto\exp[\beta( X\otimes X+Z\otimes Z)]\) with \(\beta>0\), the emitted channel of \(\mathcal P\) has Choi rank four. To see this, abbreviate \(P\otimes P\) by \(PP\) for a Pauli matrix \(P\), with \(I\) the qubit identity. The two commuting Pauli products square to the identity and \((XX)(ZZ)=-YY\). Thus \(\sigma_E=I/2\), and with \(c=\cosh(\beta/2)\), \(s=\sinh(\beta/2)\),
\[
 \sqrt{\sigma}=\frac{c^2 II+cs\,XX+cs\,ZZ-s^2 YY}{2\cosh\beta}
 =\sum_{P\in\{I,X,Y,Z\}} c_P\, PP .
\]
Tracing out \(M'\) in the recovery formula and using Pauli orthogonality gives
\(\cG(X_0)=4\sum_P c_P^2 P X_0 P\). The four orthogonal Pauli operators all have nonzero weights. For every \(T\succeq0,\ T\ne0\), the rank of \(J_{\cG}\otimes T\) is therefore at least four. The support inclusion required by \eqref{eq:sdp} cannot hold, so \(a_{\rm em}(\mathcal P)=0\). This obstructs the Petz choice even for a commuting bond. It does not obstruct the smaller memory used in \eqref{eq:gen}.

\section{Thermal Bell bonds and a boundary of locality}\label{sec:bell}

For this example take single-site ends and use two qubits \(L_i,R_i\) per site with bonds \(h_i=-g(X_{R_i}X_{L_{i+1}}+Z_{R_i}Z_{L_{i+1}})\), \(g>0\). The thermal state is a product across bonds, with unused end halves maximally mixed. Put \(t=\tanh(\beta g)\). The normalized state of each bond is
\[
 \tau=\tfrac14(II+t\,XX+t\,ZZ-t^2YY).
\]
Retain the Bell-basis measurement outcome on each of the \(\ell\) intermediate sites. This is a product of local CPTP maps to classical outputs.

\begin{prop}[Bell-wire calibration]\label{prop:bell}
For \(m=\ell+1\) bonds, the endpoint CMI given the retained outcomes is
\begin{equation}\label{eq:bell}
 I(A:C\mid B')=2\left[1-h_2\left(\frac{1+t^{m}}2\right)\right].
\end{equation}
At \(\beta g>0\) this is positive for each finite \(m\). Conditional endpoint states are separable whenever \(t^{m}\le\sqrt{2}-1\).
\end{prop}
\begin{proof}
Label a Bell state by the pair of signs of \(XX\) and \(ZZ\), which commute. A thermal bond has independent signs, each of mean \(t\), since its Bell probabilities are proportional to \(e^{\beta g(a+b)}\), \(a,b\in\{\pm1\}\). In a chain of pure Bell links, measurement of the commuting \(XX,ZZ\) at a middle site swaps the links. For instance, the product of the input-link \(XX\) signs equals the product of the measured \(XX\) sign and the endpoint \(XX\) sign; the same identity holds for \(ZZ\). At each step, conditional on the link signs and earlier outcomes, the two measured halves come from distinct product links and hence have joint state \(I/4\). The four outcomes are equiprobable, and the swapped link is again Bell with the indicated signs. Induction therefore shows that a specified record just fixes a local Pauli relabeling of the products of the original signs. The two products are independent with means \(t^m\). Up to that relabeling the endpoint Bell eigenvalues are
\[
 \frac{(1+a t^m)(1+b t^m)}4,\qquad a,b\in\{\pm1\}.
\]
Only the two active end qubits enter this calculation; the unused end halves are independent and do not affect CMI or separability. The active qubit marginals are maximally mixed. The joint entropy is twice the binary entropy of \((1+t^m)/2\). Every record has the same endpoint mutual information, proving \eqref{eq:bell}. For a Bell-diagonal two-qubit state the partial-transpose eigenvalues are the multiset \(\{1/2-\lambda_j\}\) of its Bell weights \(\lambda_j\) subtracted from \(1/2\); positivity is equivalent to separability in dimension \(2\otimes 2\) \cite{ppt}. Here \(\lambda_{\max}=(1+t^m)^2/4\), giving the stated condition.
\end{proof}

For instance, \(\beta g=1,\ \ell=3\) leaves about \(0.16652\) bits even though the conditional end state is separable. At fixed \(0<t<1\), Taylor expansion of \eqref{eq:bell} gives \(I=t^{2m}/\ln2+O(t^{4m})\). Consequently the information length in bond units is \(-1/(2\ln t)\), asymptotic to \(e^{2\beta g}/4\) as \(\beta g\to\infty\). If a common exponential length were smaller than this example's length, the ratio of its CMI to the proposed exponential would diverge as \(m\to\infty\), regardless of the finite prefactor. Thus the length cannot be uniform in temperature even at fixed \(g>0\) (here \(\|h_i\|=2g\)). The Bell mechanism is known \cite{zg,zgn}; this calibration does not show the general rate is sharp.

\paragraph{Depth three instead of a product.}
Change the Hamiltonian so that only the two bonds across \(A|B\) and \(B|C\) have this interaction, leaving all interior bonds maximally mixed. Within \(B\), reset each pair \(R_i,L_{i+1}\) across an internal bond to a perfect Bell state. Gates on even and odd bonds can be scheduled in two layers; each acts trivially on the other halves at its sites. In a third layer Bell-measure all buffer sites as before. The two thermal bonds are now the only noisy links, so the same proof gives
\[
 I(A:C\mid B')=2\left[1-h_2\left(\frac{1+t^2}2\right)\right]
\]
for every \(\ell\ge1\), independent of length and positive for \(\beta g>0\). Figure~\ref{fig:bell} contrasts the two length laws. These gates never act on \(A\) or \(C\), and the measurements use no feedback. They do, however, insert entanglement \emph{between} buffer sites. Thus even fixed-depth local channels cannot in general replace the product in \eqref{eq:state}.

\begin{figure}[htbp]
\centering\includegraphics[width=.965\linewidth]{figures/bell-calibration.pdf}
\caption{\textbf{Thermal Bell chains with two different buffer operations.} Symbols are probability-weighted sums over all retained Bell records at each integer length; lines join the exact formula values, not fits. (a) Every one of the \(\ell+1\) links is thermal and the buffer measurements are a product. (b) Only the two boundary links are thermal; the circuit prepares perfect interior links before measuring. This second construction is outside the theorem. Both panels use the same logarithmic vertical scale.}\label{fig:bell}
\end{figure}

\paragraph{The role of finite-range interactions.}
A different test separates thermal locality from separability. The full-rank separable state \(2^{-n}(I+\varepsilon Z^{\otimes n})\), \(0<\varepsilon<1\), has maximally mixed proper marginals. Its full entropy is \(n-1+h_2((1+\varepsilon)/2)\), from the two equally degenerate parity eigenvalues. For any exhaustive tripartition into nonempty pieces its unprocessed CMI is therefore \(1-h_2((1+\varepsilon)/2)>0\). Its logarithm contains a nonzero \(n\)-body parity term, absent from a bounded-range Gibbs Hamiltonian at growing \(n\). Neither full rank nor separability supplies the local reset.

\paragraph{Finite checks.}
For the reset lemma, 96 seeded qubit-input tests with quantum side information and independently drawn emission maps gave a smallest contraction margin of \(0.06365\) bits. For a model with two classical sectors and two qubit bond halves per site, 18 finite-chain tests (\(3\le n\le8\), \(\beta=0.4,1.2,2.5\)) included local compression of the end sites, allowed by endpoint data processing. For three sites at \(\beta=1.2\), diagonalization of the separately assembled \(512\)-dimensional Hamiltonian agreed with the uncompressed sequential density matrix to \(10^{-14}\) in trace norm. Both constructions used the same bond matrices. Direct summation over the Bell records reproduced \eqref{eq:bell} and the depth-three formula to within \(10^{-13}\) bits for \(\ell=1,\ldots,4\), \(\beta g=0.3,1,2\). These are consistency checks, not estimates of an optimal contraction rate. The universal claims use the operator and entropy inequalities above.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}